\documentclass[11pt]{article}
\usepackage[margin=1.08in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,longtable,array,xcolor,fancyhdr,graphicx,hyperref}
\definecolor{ink}{HTML}{15334A}
\definecolor{accent}{HTML}{8C361D}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Exact Ranks of Interval Polynomials with Coincident Roots}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\sffamily\bfseries COMBINATORICS \quad / \quad LINEAR ALGEBRA}\par\medskip
{\noindent\color{ink}\raggedright\huge\bfseries Exact Ranks of Interval Polynomials with Coincident Roots\par}
\medskip\noindent Akram Younso \quad Project director and contact \quad \href{mailto:AkramYounso@protonmail.com}{\small AkramYounso@protonmail.com}\par
\noindent{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}\par
\noindent{\color{accent}\rule{\linewidth}{.65pt}}
\begin{abstract}
For products of linear factors indexed by complements of integer intervals, we compute the exact rank over any characteristic when an arbitrary subset of the root parameters coincide and the rest are generic. The formula interpolates between the triangular tiling criterion and the distinct-length test for graceful labelings. A single additional merger can halve the rank even on trees, and never costs more. We classify the case of one free parameter, prove a splitting rule preserving independence and give an interlacing criterion for prescribed neighbor transfers.
\end{abstract}
A graceful labeling of a tree with \(m\) edges is a bijection to the ranks \(0,\ldots,m\) whose absolute edge differences are \(1,\ldots,m\), each once. We ask how the test for a given labeling changes as parameters at the ranks are merged. The graph may stay fixed throughout the test. The answer for the intermediate ranks comes from a two-multiplicity version of the GM-\/-MDS theorem {[}1{]}. At the generic endpoint the tiling interpretation is due to Ardila and Billey {[}2{]}. We derive the interval partition formula, the exceptional-position criterion and the rules for changing a prescribed tree. These rules do not establish the graceful tree conjecture. For the original labeling problem see Rosa {[}3{]}.

Let \(T\) have \(m\ge1\) edges. Place its vertices in a fixed order on
\(0,\ldots,m\). For the edge with ranks \(i<j\) use the closed integer
interval \(I_e=[i,j]\) and \(d_e=j-i\). Write
\[
 M=m(m+1)/2,\qquad \delta=M-\sum_e d_e.
\]
The determinant construction keeps all edges of this particular tree.
It interpolates between an interval test with many easy orders and
the exact length requirement. The rank test applies to arbitrary
lists of rank pairs as well.

\section*{1. The determinant}

Let \(J\) have diagonal \(a_0,\ldots,a_m\), ones immediately above it,
and zeros elsewhere. For each pair \(i<j\) form a row
\[
                  ((J^k)_{ij})_{1\le k\le m}.
\]
Work first with independent diagonal entries. For \(m\) rows write
\(P\) for their determinant in the indicated order.

We get the same determinant and ranks using the coefficient rows
in the basis \(t^{m-1},t^{m-2},\ldots,1\) of
\[
                   Q_e(t)=\prod_{l\notin I_e}(t-a_l).             \tag{1}
\]
Indeed, the \((i,j)\) entry of \((tI-J)^{-1}\) is the reciprocal of
\(\prod_{i\le l\le j}(t-a_l)\). The expansion at infinity has coefficients
\((J^k)_{ij}\) at \(t^{-1-k}\). Multiplying all rows by the characteristic
polynomial and reading the nonnegative powers performs a common
unitriangular change of columns.

Column \(k\) has zero in a row of length \(d>k\), one if \(d=k\) and a
homogeneous polynomial of degree \(k-d\) otherwise. Thus \(P\), if
nonzero, is homogeneous of degree \(\delta\). When all diagonal entries
are equal we may translate \(t\) to make them zero, preserving the
determinant. The rows then become the coordinate vectors at the
lengths. Consequently a prescribed placement is graceful exactly
when its determinant is a nonzero constant, necessarily \(\pm1\).

\section*{2. Exact rank with an arbitrary set of equal diagonal entries}

Choose \textbf{any} set of positions \(B\). Set the entries there to the
same value, translated to zero. At the other positions \(O\) use
independent indeterminates. We work over the rational function field
over any ground field. Put \(b_e=|I_e\cap B|\). For each nonempty
sublist \(S\) of rows define
\[
 c_B(S)=\left|O\cap\bigcup_{e\in S} I_e\right|
                  +\max_{e\in S} b_e-\min_{e\in S}d_e.             \tag{2}
\]

\textbf{Rank rule.} A list is independent if and only if \(|S|\le c_B(S)\)
on every nonempty sublist. Its rank is exactly
\[
             \min_{\mathcal P}\sum_{S\in\mathcal P} c_B(S),         \tag{3}
\]
over partitions into nonempty parts, with zero for the empty list.

\textbf{Proof.} Homogenize (1) to degree \(m-1\). There are \(d_e-1\) roots
at infinity and \(|B|-b_e\) roots at zero. Each root \(a_l\) for
\(l\in O\) is simple when present. The degree of the greatest common
divisor over \(S\) is
\[
  \min_S d_e-1+|B|-\max_S b_e+|O\setminus\bigcup_{e\in S}I_e|
                    =m-c_B(S).
\]
A common divisor of this degree bounds the dimension by \(c_B(S)\).

Sufficiency follows from \href{https://arxiv.org/pdf/1808.06306}{Greaves and Syatriadi {[}1{]}, Theorem 5.1}.
Their two unrestricted multiplicities are used at zero and infinity.
More explicitly, first take both distinguished roots independent and
finite, adding unused simple root coordinates if necessary. With
\(k=m\) each multiplicity vector has size \(k-1\), giving one polynomial
per row in their theorem. The common-root inequalities just obtained
are exactly the remaining condition. The cases \(m=1\) and one row are
immediate. In characteristic zero one may lift a nonzero minor modulo
a prime, since the finite-root expressions are integral polynomials.
Now make an invertible linear change of the two homogeneous coordinates
sending the two distinguished points to zero and infinity. This
preserves independence. The other roots remain algebraically
independent over the field of the two original points by invertibility
of that fractional linear change. Nonzero scalar factors in the
individual rows are immaterial. This specializes precisely to (1).

For (3) the upper bound follows by summing dimensions. For the reverse
take a maximal independent sublist \(L\). The function (2) is
nondecreasing and submodular on intersecting nonempty sublists,
by the union term and the two maxima (one of them a maximum of
\(-d_e\)). Call a sublist tight when \(c_B(S)=|L\cap S|\).
Intersecting tight sublists have tight union, using
\(c_B(R)\ge|R\cap L|\) on all nonempty \(R\). Every member of \(L\) is
in a tight singleton. Every other row belongs to a tight set, since
adding it violates an independence inequality. The maximal tight
sets therefore partition the list and have total cost \(|L|\).

\textbf{Monotonicity and a one-step bound.} Enlarging the common set by one rank cannot increase rank. More precisely, for a list of \(s\) rows write \(r\) for its old rank and \(r'\) for the new one. Then \(r'\ge\lceil r/2\rceil\). Indeed every nonempty part loses at most one unit of cost by (2), and its new cost is at least one. Take an optimal new partition. It has at most \(r'\) parts, so (3) gives \(r\le 2r'\). The factor two is attained on trees for every \(h\ge1\). On \(0,\ldots,2h\) use all edges \([0,d]\) and \([1,1+d]\) for odd \(d=1,3,\ldots,2h-1\). The edge \([0,1]\) joins the centers, and every other vertex occurs once as a leaf. Freeing zero gives all \(2h\) coordinates in disjoint pairs, whereas merging it leaves just \(h\) lengths.

\section*{3. The two endpoints of the test}

For \(B\) all positions, (2) reduces to \(1+\max d_e-\min d_e\).
Exactly the duplicate lengths obstruct independence. For \(B\) empty
the tests reduce to
\[
 \#\{e:I_e\subseteq [l,r],\ d_e\ge s\}\le r-l+1-s
         \quad(1\le s\le r-l).                                   \tag{4}
\]
Indeed apply (2) to all these edges. Conversely split any union of
intervals into consecutive blocks and apply (4) in each block with
the common minimum length.

For \(m\) distinct pairs these are exactly the triangular board tests
in \href{https://fardila.com/Articles/flags.pdf}{Ardila and Billey {[}2{]}, Theorem 6.2}.
Index the upward cells by \((i,m-j,j-i-1)\), with sum \(m-1\).
Delete the cells corresponding to our pairs. A smaller upright
triangle has coordinate lower bounds \(l,m-r,s-1\) and side \(r-l+1-s\).
Thus the remaining region can be tiled by unit rhombi if and only
if the generic determinant is nonzero.

There is an exact count of one of the three tile directions.
A downward cell indexed by \(i<j-1\) can pair with
\((i,j),(i+1,j)\) or \((i,j-1)\) in rank-pair notation. Every tiling
uses exactly \(\delta\) pairs of the first kind. The sum of lengths on
all upward cells is \(\binom{m+2}3\), and summing \(j-i-1\) over the
downward cells gives \(\binom{m+1}3\). Their difference is \(M\).
Each pair of the first kind accounts for one extra unit, and the
lengths of the deleted cells account for the rest.

Every tree admits orders passing (4). Put a parent before its
children in a rooted order. Each counted edge has its distinct
child among \(l+s,\ldots,r\). The general task is to attain zero
tiles of the counted kind while retaining the prescribed shape.

\section*{4. One parameter left to merge}

Keep only \(a_x=b\) free. In column notation a row is
\[
     e_d\quad(x\in I),\qquad e_d-b e_{d+1}\quad(x\notin I).
\]
A length \(m\) interval contains every position. With \(b=1\) the new
matrix is an incidence matrix, with one column removed, of a graph
on \(0,\ldots,m\). The two row types give edges \(0d\) and \(d(d+1)\).
A nonzero determinant is exactly a spanning tree and then equals
\(\pm b^\delta\) before this substitution.

\textbf{All possible exceptional positions for one order.} Write \(S\) for
the set of \(x\) giving nonzero determinant. Read length multiplicities
from one to \(m\). Starting with the list of all ones, the only possible
changes if \(S\ne\varnothing\) are disjoint strings
\[
                      2,1,\ldots,1,0
\]
with any number of intermediate ones. For each string with endpoints
\(d,h\), impose both tests below.

\begin{itemize}
\tightlist
\item
  \(x\) belongs to the symmetric difference of the two closed intervals
  of length \(d\).
\item
  \(x\) is outside every interval of lengths strictly between \(d\) and \(h\).
\end{itemize}

Then \(S\) is exactly the intersection of these tests. Indeed partition
the length vertices \(1,\ldots,m\) into components of the edges
\(j(j+1)\) before adding the edges to zero. A tree requires that the
former have no repetitions and that each component have exactly one
edge to zero. Equivalently, while reading the rows by length, a new
double occurrence must send exactly one copy to the next column,
the other to its own. Every subsequent single occurrence in that
string has to move on, until a missing length ends the carry. A
double occurrence of a single type gives equal rows. Outside the
strings the unique entry at each length must use its own column.
These statements also prove sufficiency and give
\(\delta=\sum (h-d)\).

In particular, one order works with \textbf{every} possible exception
\(x\) exactly when it is graceful or the following occurs. There are
\(2h\) vertices, one edge of each length except that length \(h\) is
missing and length \(h-1\) occurs on \([0,h-1]\) and \([h,2h-1]\). Indeed
every duplicated length must partition all ranks with its two
intervals. There can therefore be only one such length, and no
intervening one is possible. The alternative really occurs, already
on \(01,23,03\). The universal quantifier here is on a single placement.
Using different placements for different exceptions does not meet it.

\section*{5. Growing and splitting vertices}

Let a smaller ranked tree have nonzero determinant with arbitrary
diagonal entries over a field. Give one new rank its own variable
\(b\), keeping the old entries on their vertices.

\begin{itemize}
\tightlist
\item
  Appending a leaf on the far right at parent \(p\) multiplies the old
  determinant up to sign by \(\prod_{i<p}(b-a_i)\). Indeed all old
  rows acquire the factor \(t-b\). On polynomials modulo this factor
  the new row is evaluated at \(b\). There is the reflected version
  for the far left.
\item
  Split \(v\) by adding \(w\) immediately to its right, joining them and
  moving \textbf{any subset} of the neighbors to the left of \(v\) over to
  \(w\). Keep all other neighbors at \(v\). The new determinant is nonzero.
  This includes attaching a leaf. One can reverse left and right.
  In particular one may subdivide an arbitrary edge by doing the split
  at its higher endpoint, moving just the other endpoint.
\end{itemize}

For the split, each old interval either grows by the new rank, so
its polynomial stays unchanged, or keeps its old members, gaining
a factor \(t-b\) in (1). The side requirement ensures that no interval
loses \(v\). The new row for \(vw\) is monic of degree one higher than
the old maximum possible and is independent of \(b\). Taking the
highest possible power of \(b\) therefore recovers the old determinant
up to sign, proving the assertion. Successive splits with fresh
entries are allowed.

In particular, on a least nongraceful tree one can pass the
one-exception test with \textbf{any named leaf or degree-two vertex} as
the exception. For the leaf use deletion and for the degree-two
vertex use suppression. In either case put all the old entries
equal and use a graceful order of the smaller tree. The conclusion
allows changing that order with the exception.

\subsection*{Exact cost for leaf insertion into a graceful order}

Start with \(m\) vertices, gracefully ordered, and insert a leaf at
a gap \(x\) to reach \(m+1\) vertices. Write \(L\) for the resulting
leaf length, \(c_d\) for the indicator that the gap separates the
old endpoints at length \(d\). Keep \(a_x=b\), the other entries zero.
The old row is \(e_{d+1}\) when \(c_d=1\) and \(e_d-b e_{d+1}\) otherwise.
The new row is \(e_L\). A nonzero term must take column \(d\) for each
\(d<L\) and column \(d+1\) for each \(d\ge L\). Consequently the determinant
vanishes exactly when some \(d<L\) crosses. Otherwise it is
\[
                   \pm b^{\#\{d\ge L:c_d=0\}} .
\]
Thus the final specialization asks exactly for the remaining long
edges to cross. The fresh-variable step alone does not force this.

\section*{6. Raising a length}

For \(0\le i<j\le m-d\) let \(Q_{i,d}\) denote (1) on the interval
\([i,i+d]\). Then
\[
 Q_{i,d}-Q_{j,d}=\sum_{l=i}^{j-1}(a_l-a_{l+d+1})Q_{l,d+1}.         \tag{5}
\]
This telescopes from two adjacent intervals by removing the common
factors. In a nonzero determinant take \textbf{any} repeated length at
starts \(i,j\). Either one of the two rows can be chosen to be replaced.
By (5) at least one of the longer intervals in the sum preserves
nonvanishing and has different diagonal entries at its endpoints.
The same is true with the equalities in Section 2 already imposed.
Repeating reaches one of each length after precisely \(\delta\) steps.

There is also a simultaneous formula. Exchange adjacent parameters
\(a_i,a_{i+1}\), leaving the tree fixed. Each row for \([l,i]\) with
\(l<i\) acquires an extra \((a_{i+1}-a_i)\) times the row \([l,i+1]\).
Each \([i+1,r]\) with \(r>i+1\) gains \((a_i-a_{i+1})\) times the row
\([i,r]\). The other rows are unchanged. This follows by the same
two-factor subtraction. Multilinearity gives a sum over all subsets
of these extensions.

The replacements are row operations on the interval system. They
can change the tree itself or even break connectivity. For example
with \(01,23,03\), replace \(01\) by \(13\) and obtain a star. Preservation
of the target shape under enough raising steps, or a proof of
nonvanishing at the fully equal diagonal by another method, is the
remaining issue.

\section*{7. Exact test for a prescribed split}

The same calculation works with arbitrary neighbor transfers, including
neighbors on opposite sides. Start with a graceful donor on \(m\) vertices.
Insert rank \(x\), allow the proposed new vertex to take over \(k\) old
edges, and add its edge to the split vertex. The ranks of the old
vertices retain their order. Write the old lengths of the transferred
edges as
\[
                         0=d_0<d_1<\cdots<d_k<d_{k+1}=m
\]
where the two outside entries are sentinels. Compute the \(k+1\)
actual lengths incident to \(x\) after the split, including its bridge.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each block \([d_i+1,d_{i+1}]\) must contain exactly one of these
  lengths, written \(h_i\).
\item
  In that block no old edge of length \(d_i<d<h_i\) may cross gap \(x\).
  Here crossing means its endpoints before insertion are \(u<x\le v\).
\item
  For an ordinary graceful result require also that all old edges of
  length \(h_i\le d<d_{i+1}\) cross.
\end{enumerate}

The first two conditions are exact for the one-free-parameter test with
exception \(x\). If they hold the determinant is
\[
              \pm b^{\sum_i\#\{d:h_i\le d<d_{i+1},\ c_d=0\}} .
\]
Thus the three conditions together are exact for a graceful result.
The block rule even allows replacing the old edges by arbitrary new
edges at \(x\) provided the final graph is a tree, with no restriction
that the removed edges share a parent.

Indeed each untransferred row may use only columns \(d,d+1\) and both
are within its own block. Each new row is a single coordinate.
In every block exactly one position has to be filled by a new row.
This forces the earlier untouched rows to stay at their lengths and
the later ones to move up one. The unique possible determinant term
now gives all the assertions.

A fresh parameter does not always suffice for a fixed donor and
specified split, even choosing which endpoint inherits the old rank.
For example place the donor at \(0,\ldots,10\), with edges
\[
 (0,10),(0,9),(0,8),(0,7),(1,5),(1,3),(2,5),(4,10),(5,10),(5,6).
\]
Split rank 5, with neighbor sets \(\{2,10\}\) and \(\{1,6\}\) on opposite
ends of the bridge. Neither choice of transferred set admits a gap
passing the first two tests. This obstruction is to retaining the
specified order. Freedom to change the donor is essential to a general
argument of this kind.

\section*{8. Checks}

Run \texttt{python\ verify\_diagonal\_coalescence.py} in the supplement.
For two through six vertices take all \((n-1)\)-edge sets without a
tree restriction and all choices of \(B\). In each case compute the
rows by matrix powers, independently by multiplying the factors in
(1), and the predicted rank by enumerating partitions in (3).
There are 199,260 rank checks, 3,237 direct tiling comparisons,
19,159 single-free-position checks, 215,500 choices of a repeated
row for (5) with a successful raising move, and 9,898 adjacent
changes tested by recomputing the determinant. The calculations with
indeterminates use sampled values modulo \(10^9+7\).

The insertion check uses every graceful tree on the ranks of
orders two through eight and every gap and parent. It has 65,478
inputs with 47,458 nonzero free-variable evaluations. There are also
1,120 split and extreme insertion tests through initial order 15.
Finite differences extract the leading coefficient in the split test.

For the last block test, take each gracefully ranked tree through
order seven, each split vertex, every nonempty subset of its
neighbors to move, and all gaps. Of 35,426 choices, 10,222 have
nonzero determinant with one free parameter, and 948 are graceful.
The direct comparison includes the exponent when nonzero. The
eleven-vertex obstruction is also checked with both sets of neighbors.

\section*{References}
\begin{enumerate}
\item G. Greaves and J. Syatriadi, \href{https://arxiv.org/abs/1808.06306}{Reed--Solomon codes over small fields with constrained generator matrices}, \href{https://doi.org/10.1109/TIT.2019.2897767}{IEEE Trans. Inform. Theory 65 (2019), 4764--4770}. Theorem numbering follows the preprint.
\item F. Ardila and S. Billey, \href{https://arxiv.org/abs/math/0605598}{Flag arrangements and triangulations of products of simplices}, \href{https://doi.org/10.1016/j.aim.2007.02.014}{Adv. Math. 214 (2007), 495--524}.
\item A. Rosa, On certain valuations of the vertices of a graph, Theory of Graphs (Rome, 1966), Gordon and Breach, 1967, 349--355.
\end{enumerate}

\section*{Research support}
We welcome support from AI research laboratories for model access and computing time to extend these arguments and their formal verification.
\end{document}